\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathrsfs,amsmath,amssymb,amsthm,mathtools,esint}
\usepackage[letterpaper,textwidth=15.65cm,textheight=24.6cm,
            centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor,array,booktabs,xurl}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Pointwise lower area density and reciprocity of metric surfaces},pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng},pdfsubject={Mathematics},pdfkeywords={Metric surfaces, reciprocity, curve modulus, area density, quasiconformality}}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi

\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\numberwithin{equation}{section}

\title[Lower area density and reciprocity]{Pointwise lower area density and reciprocity of metric surfaces}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
      \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
      \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{.78\linespacing\@plus.25\linespacing\@minus.12\linespacing}%
  {.28\linespacing}{\normalfont\normalsize\bfseries\raggedright}}
\makeatother

\date{}

\newcommand{\dd}{\,\mathrm d}

\newcommand{\diam}{\operatorname{diam}}

\newcommand{\Mod}{\operatorname{Mod}}
\newcommand{\HH}{\mathcal H}
\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\Jac}{\operatorname{J}}
\begin{document}
\begin{abstract}
We show that a metric surface of locally finite Hausdorff area is reciprocal whenever the lower area density is finite at every point, with no common bound. More precisely, we prove the sharp product bound $\pi/2$ for the corresponding roots of conjugate moduli of crossing quadrilateral families, and determine the optimal reverse modulus distortion $(H^{-1}(K))^2/K$ of a one-sided quasiconformal homeomorphism from a Euclidean planar domain.
\end{abstract}
\maketitle

\section{Introduction and main results}
The purpose of metric uniformization is to recover conformal coordinates without assuming a smooth metric tensor. In the classical planar case a quadrilateral and its conjugate quadrilateral carry reciprocal moduli. This relation expresses both the analytic duality of extremal densities and the topological fact that joining curves in one direction intersect those in the other. Rajala's uniformization theorem \cite{Raj} extended the reciprocality approach to nonsmooth surfaces of finite area. Romney \cite{Rom} subsequently sharpened the universal modulus distortion constants for reciprocal surfaces admitting simply connected planar parametrizations. These results concern the existence and quality of parametrizations; they leave open how weak a local area hypothesis already guarantees reciprocity.

A particular difficulty is that pointwise lower area density need not give a common estimate, or even an upper density estimate at any prescribed scale. The distinguishing feature of the result below is that one can turn this sparse control of scales into an estimate for intersections of curves, before having any parametrization. It thus gives a direct local-to-global mechanism for the reciprocality criterion and, by passing from quadratic modulus to conjugate exponents, separates the geometric intersection estimate from specific Hilbert-space arguments.

For a metric space $Y$, we write $m=\HH_Y^2$, normalized to be Lebesgue area in the plane. For a curve family $\Gamma$, $\Mod_p\Gamma$ is the infimum of $\int\rho^p\dd m$ over nonnegative Borel densities whose line integral is at least one on all rectifiable members of $\Gamma$. Restricting to rectifiable curves does not affect any of the bounds below: on compact sets of finite area, locally rectifiable curves of infinite length are automatically admissible for $\rho+\varepsilon$ for every $\varepsilon>0$. A metric surface is a metric space homeomorphic to a two-manifold, possibly with boundary. For a closed topological quadrilateral $Q$ in a metric surface, let $\Gamma(Q)$ and $\Gamma^*(Q)$ be the two families of paths in $Q$ connecting opposite sides, with consecutive sides alternating between the two families.

The reciprocal-surface criterion of Rajala and subsequent work characterizes surfaces admitting quasiconformal parametrizations. In his survey, Ntalampekos \cite[Theorem 5.8]{Nta} records reciprocity under a common pointwise upper area-density bound, due to Rajala and Rajala--Rasimus--Romney. His Question~5.9 asks whether reciprocity follows under each successively weaker hypothesis: pointwise finite upper density, uniformly bounded lower density, or pointwise finite lower density. The survey observes that the last of these already implies the vanishing point-capacity condition. The missing part is the upper quadrilateral modulus-product bound, which by \cite[Theorem 5.10]{Nta} characterizes reciprocity (with the additional boundary point-capacity condition when the boundary is nonempty). Our first result answers all three questions by using only the weakest hypothesis.

\begin{theorem}\label{main}
Suppose a metric surface $X$ of locally finite Hausdorff area satisfies
\begin{equation}\label{density}
 \forall x\in X,\qquad
 \liminf_{r\downarrow0}\frac{\HH_X^2(B(x,r))}{\pi r^2}<\infty .
\end{equation}
Then $X$ is reciprocal. More precisely, for every closed quadrilateral $Q\subset X$ and $1<p<\infty$, with $p'=p/(p-1)$,
\[
 \Mod_p(\Gamma(Q))^{1/p}
 \Mod_{p'}(\Gamma^*(Q))^{1/p'}\le\frac{\pi}{2}.
\]
The constant is optimal for every such $p$, already among normed planes. In particular all three conditions in Ntalampekos's Question~5.9 imply reciprocity.
\end{theorem}

The pointwise condition \eqref{density} cannot be relaxed to hold only almost everywhere: the disk-collapse metric of \cite[Example 5.3]{Nta} satisfies \eqref{density} at almost every point, yet fails to be reciprocal. The conjugate-modulus bound follows from a more general incidence result, stated in terms of average path measures.

\begin{theorem}\label{incidence}
Let $Y$ be a compact metric space with finite $m=\HH_Y^2$ satisfying \eqref{density} at every point. Let $1<p<\infty$, and let $\Pi$ be a finite Borel measure on pairs $(\lambda,c)$, where $\lambda:[0,1]\to Y$ is a nonconstant Lipschitz path with $c\in(0,\infty)$ and $\Lip\lambda\le c$. Suppose its averaged parameter measure satisfies
\begin{equation}\label{average}
 \int c\int_0^1\mathbf1_E(\lambda(u))\dd u\dd\Pi(\lambda,c)
 \le\int_E g\dd m
\end{equation}
for all Borel $E\subset Y$, where $g$ is nonnegative in $L^p(m)$. Then for $p$-modulus almost every nonconstant rectifiable path $\gamma$ in $Y$,
\[
 \int\#\bigl(|\gamma|\cap|\lambda|\bigr)\dd\Pi(\lambda,c)
 \le\frac\pi2\int_\gamma g\dd s .
\]
Here $|\gamma|$ denotes the image of a path, the intersections count distinct image points, and an infinite intersection has count $+\infty$. The coefficient $\pi/2$ is sharp.
\end{theorem}

Finally we give a quantitative reverse inequality when the source is Euclidean. Write
\[
 H(R)=\frac2\pi\bigl(\sqrt{R^2-1}+\arcsin(1/R)\bigr),
 \qquad R\ge1 .
\]

\begin{theorem}\label{inverse}
Let $X$ be a metric surface satisfying \eqref{density}, and let $F:\Omega\to X$ be a homeomorphism from a Euclidean planar domain onto $X$ or an open portion of it. If
\[
 \Mod_2(\Gamma)\le K\Mod_2(F\Gamma)
 \quad\text{for every curve family in }\Omega,
\]
then $K\ge1$ and
\[
 \Mod_2(F\Gamma)\le
 \frac{(H^{-1}(K))^2}{K}\Mod_2(\Gamma)
 \quad\text{for every such family}.
\]
The function $H$ is strictly increasing from $[1,\infty)$ onto $[1,\infty)$, and the reverse modulus constant is optimal for every $K\ge1$.
\end{theorem}

For $p=2$, the sharp bound $\pi^2/4$ for reciprocal surfaces also follows from optimal quasiconformal uniformization \cite[Equation~(5.5)]{Nta}. Here we obtain the conjugate-exponent bound for all $1<p<\infty$ directly from \eqref{density}, prior to uniformization, by combining a compact-path formulation of modulus--measure duality (cf.~\cite{ADS}) with a two-parameter intersection estimate. \par The key difficulty for incidence is that although the Hausdorff upper density is controlled at almost every point, intersections of curves may concentrate in exceptional sets. We prove an avoidance lemma by classifying good radii with a simultaneous doubling estimate and points where all sufficiently small radii fail that estimate. Section~\ref{sec:avoid} proves this avoidance result; Section~\ref{sec:count} derives the sharp counting constant from two path parameters. Section~\ref{sec:dual} converts the incidence estimate to a product of moduli, and Section~\ref{sec:inverse} determines the optimal inverse distortion. The same estimate also supplies the inverse curve-speed control needed before using common-source metric differentials in the quantitative reverse inequality.

\section{Avoiding intersections on Hausdorff-null sets}\label{sec:avoid}
We work with the hypotheses of Theorem~\ref{incidence} until Section~\ref{sec:dual}. All balls are relative open balls of $Y$; $aB$ denotes the concentric ball with radius scaled by $a$. We may use a fixed nonnegative Borel representative of $g$.

\begin{lemma}\label{avoid}
For every $m$-null set $N\subset Y$, $p$-modulus almost every nonconstant rectifiable curve $\gamma$ in $Y$ satisfies
\[
 \Pi^*\{(\lambda,c): |\gamma|\cap|\lambda|\cap N\ne\varnothing\}=0,
\]
where $\Pi^*$ denotes the outer measure induced by $\Pi$.
\end{lemma}

\subsection{Ball encounter estimates and a maximal function}
Fix $\Delta>0$ and restrict the plan to paths whose image diameter is at least $\Delta$. This restriction preserves the upper bound \eqref{average}. For a ball $B$ of radius $r<\Delta/100$, let $\beta(B)$ be the restricted plan mass of paths meeting $5B$. From a point of such a path meeting $5B$, at least one direction of the path reaches outside $10B$, since the whole path has diameter at least $\Delta>100r$. Before the first exit, the parameter length multiplied by $c$ is at least $r$ by the Lipschitz bound. Therefore \eqref{average} yields
\[
 \beta(B)\le r^{-1}\int_{10B}g\dd m .
\]
For any nonconstant rectifiable $\gamma$ of diameter greater than $100r$ meeting $5B$, it similarly spends length at least $r$ in $10B$. Hence with
\begin{equation}\label{HB}
 h_B=r^{-2}\mathbf1_{10B}\int_{10B}g\dd m
\end{equation}
we have $\int_\gamma h_B\dd s\ge \beta(B)$. If $5B_i$ cover a portion of $N$, summing these bounds for the balls met by $\gamma$ dominates the outer plan measure of all paths intersecting $\gamma$ in that portion. Enlarging this sum to all the chosen balls does not decrease it.

For $f\ge0$ define the noncentered maximal function with enlarged denominator
\[
 \mathcal Mf(x)=\sup_{x\in B}\frac{\int_B f\dd m}{m(5B)},
\]
where zero denominator is assigned ratio zero; radii may be bounded by $2\diam Y+1$. For $t>0$ its strict superlevel set is open, the union of the balls whose displayed ratio is greater than $t$. Select a countable disjoint subfamily of these balls with fivefold dilates covering that union, by the $5r$ covering lemma: one may partition radii into dyadic size classes, selecting a maximal disjoint subfamily in each class among balls not meeting earlier selections. Any omitted ball meets a selected ball of radius at least half its radius, hence lies in the fivefold dilation of that ball. Disjoint open balls are countable in a separable space. Then
\[
 m\{\mathcal Mf>t\}\le\sum_i m(5B_i)
      \le t^{-1}\sum_i\int_{B_i}f\dd m\le t^{-1}\|f\|_1.
\]
For $1<s<\infty$ write $f=f_1+f_2$, where $f_1=f\mathbf1_{\{f>t/2\}}$. Since $m(B)\le m(5B)$ and the ratio is zero when $m(5B)=0$, we have $\mathcal M f_2\le t/2$. Subadditivity and the preceding weak bound give
\[
 m\{\mathcal M f>t\}\le (2/t)\int_{\{f>t/2\}} f\,\dd m .
\]
Integrating against $s t^{s-1}\dd t$ and using Tonelli's theorem yields
\[
 \|\mathcal M f\|_s^s\le 2s\!\int f(x)\!\int_0^{2f(x)}t^{s-2}\dd t\,\dd m(x)
 =\frac{s2^s}{s-1}\|f\|_s^s.
\]

\subsection{The good-scale portions}
Put $D=100^6$. For each integer $k\ge1$, let $E_k$ be the set of points admitting arbitrarily small centered balls $B=B(x,r)$ satisfying both
\begin{equation}\label{twobounds}
 m(100B)\le kr^2,\qquad m(100B)\le Dm(B).
\end{equation}
Take any open set $U\supset N$. For points of $N\cap E_k$ select candidate balls satisfying \eqref{twobounds}, with arbitrarily small radii bounded above by a prescribed $\eta<\Delta/100$ and $100B\subset U$. The $5r$ covering lemma gives disjoint $B_i$ whose fivefold dilates cover $N\cap E_k$. For any nonnegative $f\in L^{p'}$ and any $x\in B_i$,
\begin{align*}
 \int h_{B_i}f\dd m
 &=r_i^{-2}\left(\int_{10B_i}g\dd m\right)
                 \left(\int_{10B_i} f\dd m\right)\\
 &\le r_i^{-2}m(50B_i)^2\,
         \mathcal M(g\mathbf1_U)(x)\mathcal Mf(x)\notag\\
 &\le kD\,m(B_i)\mathcal M(g\mathbf1_U)(x)\mathcal Mf(x).
\end{align*}
The maximal ratios are tested by the ball $10B_i$, which contains $x$, and its fivefold denominator is $m(50B_i)$. For the final step use each bound in \eqref{twobounds} on one of the two factors $m(50B_i)$. If $m(B_i)=0$, then $m(100B_i)=0$ and the displayed integral is zero. Otherwise average the inequality over $x\in B_i$. Summing on the disjoint balls and using H\"older and the two strong maximal bounds shows
\begin{equation}\label{normcontrol}
 \left\|\sum_i h_{B_i}\right\|_p\le
      C_p kD\|g\mathbf1_U\|_p.
\end{equation}
For countable collections, the dual estimate holds for every finite partial sum and passes to the full sum by monotone convergence, yielding a function in $L^p(m)$ with no bounded-overlap requirement on the dilated balls $10B_i$. As $N$ is null, choose a sequence of open neighborhoods $U_l\supset N$ with $C_p kD\|g\mathbf1_{U_l}\|_p\le2^{-l}$ by outer regularity and absolute continuity of the integral. Perform the construction at each $l$, also forcing all ball radii below $2^{-l}$. The resulting nonnegative densities $\psi_l$ then satisfy $\|\psi_l\|_p\le2^{-l}$ and their line integrals along every fixed nonconstant $\gamma$, for all sufficiently large $l$, dominate the restricted outer intersection mass on $N\cap E_k$, by \eqref{HB}.

\subsection{Points with permanent failure of doubling}
If $x\notin\bigcup_k E_k$, hypothesis \eqref{density} gives some $k$ and sufficiently small initial radius $r_0$ so that the first inequality in \eqref{twobounds} holds but the simultaneous two inequalities fail at all $r\le r_0$. This uses only the good sequence from the liminf at the enlarged scale $100r$, not density of that sequence. Set $r_j=100^{-j}r_0$ and $B_j=B(x,r_j)$. The first inequality holds initially and propagates: failure of the second gives
\[
 m(B_j)<D^{-1}m(100B_j)\le k r_j^2/D\le k r_{j+1}^2,
\]
which is the first inequality at the next radius since $100B_{j+1}=B_j$. In fact the stronger relation $m(B_j)<D^{-1}m(B_{j-1})$ applies throughout. Induction and monotonicity in the radius give some finite $C_x$ such that $m(B(x,r))\le C_xr^6$ for all sufficiently small $r$: the exponent is six because $D=100^6$. Note that $m(B_j)=0$ is compatible with this recurrence: failure of the second inequality in \eqref{twobounds} forces $m(100B_j)>0$, so the strict inequality $m(B_j)<D^{-1}m(100B_j)$ remains valid.

Group these remaining points into sets $F_k$ on which $m(B(x,r))\le kr^6$ for all $0<r<1/k$. The preceding pointwise result ensures they are covered by countably many such groups. On $N\cap F_k$ use Hausdorff-null covers by balls centered in that set with arbitrarily small radii and arbitrarily small sum of $r_i^2$: choose sufficiently fine Hausdorff covers, replace each member intersecting the set by a ball centered at a meeting point with radius at most twice its diameter, and cover the $i$th singleton by a ball of radius $\min\{\delta/2,\sqrt{\varepsilon}\,2^{-i}\}$, $i\ge1$. These radii respect the mesh $\delta$ and contribute at most $\varepsilon/3$ to the squared-radius sum. Require also $10r_i<1/k$ and $r_i<\Delta/100$. For each such ball, \eqref{HB} and H\"older in $10B_i$ give
\[
 \|h_{B_i}\|_p
 \le r_i^{-2}m(10B_i)\|g\|_p\le 10^6 k r_i^4\|g\|_p .
\]
Since $r_i^4\le r_i^2$ for $r_i\le1$, Minkowski's inequality shows that the sum $\sum_i \|h_{B_i}\|_p$ can be made arbitrarily small without passing to a disjoint subfamily. At successive covers choose $\psi_l$ with $\|\psi_l\|_p\le2^{-l}$ and maximal radius at most $2^{-l}$; their line integrals on any fixed nonconstant $\gamma$ again dominate the restricted outer intersection mass for all sufficiently large $l$.

For each fixed group $E_k$ or $F_k$, the nonnegative sum $\sum_l \psi_l$ is in $L^p$ by Minkowski. If the relevant outer intersection mass is positive, then its line integral is infinite on $\gamma$, by summing a uniform positive lower bound from all sufficiently late $l$. Such curves form a zero-modulus family, since any positive scalar multiple of this sum is admissible. Finally take the countable union over the groups and over restrictions $\Delta=1/n$, $n\ge1$. Each nonconstant plan path belongs to one of these restrictions and the groups exhaust $N$, so countable subadditivity of outer measure yields the lemma. Because the construction only uses open neighborhoods and outer covers of $N$, it applies to arbitrary $m$-null subsets $N\subset Y$.

\section{Counting intersections by the two path parameters}\label{sec:count}
\subsection{Usual density upper bounds almost everywhere}
We first establish that outside a Borel $m$-null set $N_0$,
\begin{equation}\label{gdensity}
 g(x)<\infty,\qquad
 \limsup_{r\downarrow0}\frac{\int_{B(x,r)} g\dd m}{\pi r^2}\le g(x).
\end{equation}
Although this upper density bound is classical for Hausdorff measure, we include a self-contained proof to keep track of the sharp constant $1$ in the non-doubling setting.

Fix $a>1$ and denote by $E$ the points having arbitrarily small balls with $m(B(x,r))>a\pi r^2$. Choose an open $U\supset E$ and a maximum radius $\eta>0$. Use candidate balls in $U$ with radii below $\eta$, and whose boundaries have zero $m$ measure. The latter restriction is legitimate because for each center only countably many sphere radii have positive measure, and since $m(B(x,r'))\to m(B(x,r))$ as $r'\uparrow r$, the strict density inequality survives a small reduction of any candidate radius. The disjoint selection by the $5r$ lemma gives balls $B_i$ such that their fivefold dilates cover $E$. More strongly, their union covers $E$ except for a set of zero Hausdorff area. To see this, delete the measure-zero boundaries of selected balls. Any point of $E$ outside their union and the boundaries is outside the closures of every finite initial segment of selected balls. Since its candidate radii can be arbitrarily small, it admits a candidate avoiding those finitely many closed balls. By the greedy selection property that candidate is contained in the fivefold dilate of some selected ball after the finite initial segment. The leftover set is therefore covered by the fivefold tail dilates for every finite initial segment. The disjoint density estimates give $\sum_i r_i^2\le m(U)/(a\pi)<\infty$. Thus the diameters and the total squared-diameter costs of the tail dilates tend to zero. The leftover set has zero Hausdorff area. If there are only finitely many selected balls the same argument leaves only their boundaries.

We may consequently cover $E$ by the selected balls plus a Hausdorff-null set at arbitrarily fine scale. The normalized Hausdorff area cost of each ball satisfies
$(\pi/4)(\diam B_i)^2\le\pi r_i^2<m(B_i)/a$. Thus by taking $\eta\downarrow0$ the outer area of $E$ is at most $m(U)/a$. Let $U$ decrease in outer measure toward the outer measure of $E$; since $a>1$ and the total area is finite, $m^*(E)=0$. Taking a countable union over rational $a>1$ proves the almost-everywhere upper bound
\[
 \limsup_{r\downarrow0}m(B(x,r))/(\pi r^2)\le1.
\]

For a continuous function $f$ on $Y$, at these points $\int_{B(x,r)}|f-f(x)|\dd m=o(r^2)$ by uniform continuity. For general $g\in L^p$, approximate it by nonnegative continuous functions $f_j$ in $L^p$ (density holds for a finite regular Borel measure on compact metric $Y$). Select a subsequence along which $f_j(x)\to g(x)$ and $\mathcal M(|g-f_j|)(x)\to0$ almost everywhere; this follows by choosing summably small $L^p$ errors both before and after the strong maximal bound and using Markov plus Borel--Cantelli. At such a point
\[
 \int_{B(x,r)} |g-f_j|\dd m
       \le m(B(x,5r))\mathcal M(|g-f_j|)(x).
\]
The scaled measure of the enlarged ball has limsup at most $25$ by the upper density bound. Divide by $\pi r^2$, apply the continuous-function result to $f_j$, let $r\downarrow0$ with $j$ fixed, then let $j\to\infty$. This proves \eqref{gdensity}. We may include all exceptions in a Borel null set by regularity.

\subsection{Removing bad intersections and parameter times}
Consider the sum of the pushforwards of $\Pi$ under the two endpoint maps $(\lambda,c)\mapsto\lambda(0),\lambda(1)$. It is a finite Borel measure on compact metric $Y$, whose singular part relative to $m$ is concentrated on a Borel null set $N_1$. Apply Lemma~\ref{avoid} to $N=N_0\cup N_1$. For modulus almost every rectifiable nonconstant $\gamma$ we may assume $\Pi$-almost every plan path has no intersection with $\gamma$ in $N$. Also its endpoints do not lie in $|\gamma|$: the singular part is covered by $N_1$, and the absolutely continuous part has zero mass on $|\gamma|$, since a rectifiable curve is Hausdorff two-null. The latter follows by covering its arclength-parametrized image by $O(L/\eta)$ sets of diameter at most $\eta$, of total squared cost tending to zero. Reparameterize the fixed $\gamma$ by arclength on $[0,L]$. If its $g$ line integral is infinite there is nothing to prove; otherwise keep it fixed with finite integral and the preceding conclusions.

There is one further useful encounter estimate, for a restriction $\Pi_\Delta$ to image diameter at least $\Delta$. For $r<\Delta/10$,
\begin{equation}\label{enc}
 \Pi_\Delta\{\lambda:|\lambda|\cap B(x,r)\ne\varnothing\}
       \le r^{-1}\int_{B(x,2r)}g\dd m.
\end{equation}
A path meeting $B(x,r)$ must leave $B(x,2r)$ on at least one side, and before doing so its parameter time multiplied by $c$ is at least $r$. Then \eqref{average} gives the estimate.

Fix $\epsilon>0$. For each positive integer $j$, let $T_j$ be the set of times $t\in[0,L]$ with $x=\gamma(t)\notin N$, $g(x)\le j$ and
\begin{equation}\label{tj}
 \int_{B(x,r)}g\dd m\le\pi r^2(g(x)+\epsilon)
 \quad\text{for every }0<r<1/j.
\end{equation}
Each $T_j$ is Borel measurable: by monotone convergence it suffices to test rational radii $r\in(0,1/j)\cap\mathbb Q$, and for fixed $r>0$ the function $x\mapsto\int_{B(x,r)}g\dd m$ is lower semicontinuous (by Fatou's lemma applied to the open balls $B(x,r)$), hence Borel. Since $\gamma$ is continuous and $g$ is Borel, $T_j$ is Borel. The sets $T_j$ increase and exhaust all times whose image is outside $N$, by \eqref{gdensity}. If a measurable subset $A\subset T_j$ has Lebesgue time measure zero, then the restricted plan paths meeting $\gamma(A)$ have outer measure zero. Indeed cover $A$ by intervals centered at its points with radii $r_i$ as small as desired and sum of radii arbitrarily small, possible from its time outer measure zero. The image of each interval lies in the corresponding closed metric ball of radius $r_i$ centered at $\gamma(t_i)$; use open balls of twice that radius if necessary. For sufficiently small choices, \eqref{enc} followed by \eqref{tj} bounds the plan mass encountering each image by $C(j+\epsilon)r_i$. The sum can be made arbitrarily small. Letting $\Delta=1/n$ gives the same assertion for the whole plan.

In particular times $0,L$ and non-density points of any fixed $T_j$ within $T_j$ contribute no intersections in this sense. Discarding these countably many null time subsets, for $\Pi$-almost every path each distinct intersection point with the fixed $\gamma$ has a representation by some interior time $t_0$ of $\gamma$ that belongs to a $T_j$ and is a Lebesgue density point of $T_j$ and every later $T_k$. Its path time $u_0$ is also interior, because endpoints of plan paths were excluded. 

\subsection{The parameter diamond}
For the measurable $T_j$ above, a plan pair and $r>0$, define
\[
 I_{j,r}(\lambda,c)=\frac1{2r^2}\int_{T_j}\int_0^1
             c\,\mathbf1_{\{d(\gamma(t),\lambda(u))<r\}}\dd u\dd t.
\]
By Tonelli, \eqref{average} and \eqref{tj}, for $0<r<1/j$,
\[
 \int I_{j,r}\dd\Pi
 \le\frac1{2r^2}\int_{T_j}\int_{B(\gamma(t),r)}g\dd m\dd t
 \le\frac\pi2\int_0^L(g(\gamma(t))+\epsilon)\dd t.
\]
Suppose $\gamma(t_0)=\lambda(u_0)$ at an intersection surviving the preceding exclusions. For a fixed $j$ large enough that $t_0$ is a density point of $T_j$, the set of pairs satisfying
\[
 |t-t_0|+c|u-u_0|<r
\]
is contained in the distance-$r$ set in the integrand by the unit Lipschitz bound of $\gamma$ and the $c$-Lipschitz bound of $\lambda$. For small enough $r$ it lies strictly inside the two parameter intervals. With respect to $\dd t\,c\dd u$ it has area $2r^2$ by elementary integration of its triangular slices. Restricting $t$ to $T_j$ loses at most $2r$ times the length of missing times within $(t_0-r,t_0+r)$, which is $o(r^2)$ by the density property. Thus this intersection contributes at least $1-o(1)$ to $I_{j,r}$.

For any finite number of distinct intersection image points choose representations as above and a common sufficiently large $j$. Their representing pairs are distinct, and for $r$ sufficiently small the corresponding diamonds are disjoint, with each contributing at least $1-o(1)$. Hence on the full-plan set already specified,
\[
 \#(|\gamma|\cap|\lambda|)
 \le \lim_{j\to\infty}\liminf_{n\to\infty}I_{j,1/n}(\lambda,c).
\]
This inequality also holds for infinite intersections by using arbitrarily many distinct points. The left side is measurable: the condition of having at least $k$ distinct intersection points is the countable union over integers $l$ of the conditions of having $k$ common points mutually separated by at least $1/l$; each condition is closed under uniform convergence of the paths by compactness of the two parameter intervals. The limit in $j$ on the right is nondecreasing because the $T_j$ increase. Fatou's lemma in $n$ and monotone convergence in $j$, using the uniform expectation bound above, give
\[
 \int\#(|\gamma|\cap|\lambda|)\dd\Pi
       \le\frac\pi2\left(\int_\gamma g\dd s+\epsilon L\right).
\]
The prior null exceptions in $\gamma$ came from Lemma~\ref{avoid}; the time argument applies separately to each fixed good $\gamma$ and each fixed $\epsilon$. Taking a sequence of positive $\epsilon$ tending to zero proves the inequality of Theorem~\ref{incidence}.

For sharpness let $Y=[0,1]^2$ with the $\ell^1$ distance and measure normalized as above. Its norm unit ball has Euclidean area two, and its Hausdorff area is $(\pi/2)\dd x\dd y$ by the normed-space area identity (also obtainable by a linear rotation and dilation to a maximum-norm plane). Choose as the plan the $x$-uniform family of vertical unit segments, parameterized by length, with $c=1$ and density $g=2/\pi$. Each horizontal unit segment meets every vertical unit segment in exactly one point, so the intersection count integral is one, equal to the right side. The horizontal segments have positive $p$-modulus by H\"older applied to each and integration in the transverse coordinate. Thus no smaller constant holds outside a zero-modulus family.

\section{Conjugate modulus of crossing families}\label{sec:dual}
\subsection{A compact path duality argument}
Let $Y$ be as before and let $\Lambda$ be a family of nonconstant rectifiable paths whose images have a common positive diameter lower bound. Assume its defining conditions are invariant under reparameterization, and for every finite $L$ the set $K_L$ of all pairs $(\lambda,c)$ satisfying those conditions and $\Lip\lambda\le c\le L$ is compact in the uniform-path and scalar-parameter topology. For instance for paths whose endpoints belong to specified disjoint compact sets in $Y$, these conditions hold by Arzel\`a--Ascoli and the closed endpoint conditions. Put
$A_L=\Mod_{p'}\{\lambda\in\Lambda:\operatorname{length}\lambda\le L\}$.
The constraints defining this modulus can equivalently be written
\[
 \int f\dd\sigma_{\lambda,c}\ge1\quad((\lambda,c)\in K_L),
 \qquad \sigma_{\lambda,c}=c\,\lambda_*\dd t,
\]
for nonnegative Borel densities $f$. In one direction, the actual path-arclength measure is bounded by $c$ times its parameter measure, so every admissible density satisfies these inequalities. In the opposite direction use an arclength reparameterization rescaled to $[0,1]$ and choose $c$ equal to the path length; the constraint then gives the original arclength integral. The moduli $A_L$ increase to $\Mod_{p'}(\Lambda)$: monotonicity gives one inequality, and adding the constant $1/L$ to densities admissible for the truncated family covers the longer paths, increasing their $L^{p'}$ norms by at most $m(Y)^{1/p'}/L$.

Suppose $0<A_L<\infty$. Let $\mathcal P_L$ be the set of all averages of the measures $\sigma_{\lambda,c}$ against probability measures on $K_L$. This is a compact convex set of finite measures in the weak-star topology of the dual of $C(Y)$, since $K_L$ is compact and the function $(\lambda,c)\mapsto\int f\dd\sigma_{\lambda,c}$ is continuous for every continuous test function $f$ by uniform convergence. The latter continuity shows the probability-to-average map is continuous, yielding compactness. The set of all measures $g m$ with nonnegative $g$ and $\|g\|_p\le A_L^{-1/p'}$ is also compact convex in that topology, from the weak compactness of the bounded positive ball in reflexive $L^p(m)$ and continuity of testing against $C(Y)\subset L^{p'}(m)$. Indeed, nonnegativity is the intersection of the weakly closed half-spaces $\int g\varphi\,\dd m\ge0$ for all nonnegative $\varphi\in L^{p'}(m)$.

These two sets intersect. Otherwise strict separation of compact convex sets in the weak-star locally convex space would give a continuous real function whose integral over every element of $\mathcal P_L$ is strictly greater than its supremum over the second set, possibly after changing sign. This supremum equals $A_L^{-1/p'}\|f_+\|_{p'}$ by H\"older and its extremizer; replacing the separator $f$ by its positive part does not decrease any of the former integrals, since those measures are positive. Thus for a nonnegative continuous $f$,
\[
 a_f:=\min_{(\lambda,c)\in K_L}\int f\dd\sigma_{\lambda,c}
 > A_L^{-1/p'}\|f\|_{p'}.
\]
The left side is positive and $f/a_f$ is admissible for the constraints, with energy $(\|f\|_{p'}/a_f)^{p'}<A_L$, a contradiction also when $\|f\|_{p'}=0$, since the energy is then zero and $A_L>0$. It follows that some probability plan $\Pi_L$ on $K_L$ has an average parameter measure equal to $g_L m$ with
\begin{equation}\label{boundg}
 \|g_L\|_p\le A_L^{-1/p'}.
\end{equation}
This yields a self-contained compact-path version of the modulus--measure duality of Ambrosio--Di Marino--Savar\'e \cite{ADS}; replacing exact arclength by the upper-speed measure $\sigma_{\lambda,c}$ secures weak-star continuity on $K_L$.

Let every path in another family $\Gamma$ meet every path in $\Lambda$ in at least $\kappa_0\ge1$ distinct points. Theorem~\ref{incidence} applied to $\Pi_L$ implies
$\int_\gamma (\pi/(2\kappa_0))g_L\dd s\ge1$ for $p$-modulus almost every nonconstant rectifiable member $\gamma$ of $\Gamma$. A zero-modulus exceptional family can be accounted for by adding a density of arbitrarily small $L^p$ norm admissible for it. If needed, add another arbitrarily small positive constant to cover all locally rectifiable curves of infinite total length. Thus
\[
 \Mod_p(\Gamma)^{1/p}\le\frac{\pi}{2\kappa_0}\|g_L\|_p
     \le\frac{\pi}{2\kappa_0} A_L^{-1/p'}.
\]
Letting $L\to\infty$ proves
\begin{equation}\label{crossbound}
 \Mod_p(\Gamma)^{1/p}\Mod_{p'}(\Lambda)^{1/p'}\le\frac\pi{2\kappa_0}
\end{equation}
when the moduli are finite, with the zero-modulus cases immediate. In fact if the right family's modulus is positive, the left one is automatically finite under these crossing conditions. The compactness hypothesis is used only for the right family in deriving its plan.

\subsection{Quadrilaterals and sharp reciprocity}
For a closed quadrilateral $Q$ in a metric surface $X$ as in Theorem~\ref{main}, its restricted metric makes it a compact space $Y=Q$ satisfying the pointwise lower density condition: $\HH^2_Q$ is the restriction of the ambient Hausdorff measure (its coverings can be intersected with $Q$ without increasing diameters), and the relative balls have at most the ambient area. The moduli of curve families in $Q$ are the same whether computed in $Q$ or $X$, by restricting a density to $Q$ or extending it by zero. The opposite side sets are disjoint compact, so their mutual distances are positive. Constant densities equal to the reciprocal of the corresponding side distance show both moduli finite, and the endpoint condition makes the speed-bounded path pairs compact as above.

Every path connecting one pair of opposite sides meets every path connecting the other pair. This is the topological crossing property of a closed disk with four alternating marked sides, valid also for paths following the boundary. For example pull back by a homeomorphism to the unit square. Parameterize one path from the left side to the right and the other from the bottom to the top; their coordinate difference on the parameter square has first component nonpositive and nonnegative on the corresponding two vertical parameter edges, and second component of opposite prescribed signs on the horizontal edges. The two-dimensional intermediate value theorem gives a parameter pair with equal coordinates. Thus apply \eqref{crossbound} with $\kappa_0=1$ to prove the conjugate-modulus assertion of Theorem~\ref{main}.

Sharpness follows again in the $\ell^1$ unit square: the area density is $\pi/2$ and the constant one is admissible for each opposite-side connecting family because every such path has norm length at least one. The parallel horizontal segments give a modulus lower bound $\pi/2$ for the horizontal family in any exponent $p>1$, by H\"older along the length-one segments and integration over the transverse coordinate; vertical segments give the same for the vertical family in exponent $p'$. Hence their respective roots multiply to $\pi/2$.

For reciprocity take $p=2$. The uniform upper quadratic product is then $\pi^2/4$. At a boundary point (or any point), pointwise finite lower area density implies the remaining point-capacity condition directly. Choose arbitrarily small radii $r_j\to0$ with area $\HH_X^2(B(x,r_j))\le C_x r_j^2$ for a finite fixed $C_x$, and pass to a subsequence with $r_{j+1}<r_j/4$. The disjoint annuli $r_j/2<d(x,\cdot)<r_j$ each have a density $(2/r_j)$ times their indicator, with energy at most $4C_x$. Any rectifiable curve from the inner ball $B(x,r_N/2)$ to the exterior of a fixed ball $B(x,R)$, for $R>r_1$, must cross all of the first $N$ annuli, since distance to $x$ is a continuous $1$-Lipschitz function. Its length in each annulus is at least $r_j/2$, so the average of the $N$ densities is admissible. Their supports are disjoint, giving total energy at most $4C_x/N$. Thus the modulus for going from shrinking balls to this fixed exterior tends to zero. The same argument permits any fixed $R$ by beginning at an appropriately small first radius. Therefore the point-capacity condition holds wherever required. The quadrilateral characterization in \cite[Theorem 5.10]{Nta}, also based on \cite{NR}, now gives reciprocity, including for surfaces with boundary. The other two conditions of Question~5.9 each imply \eqref{density}, completing Theorem~\ref{main}.

\section{Recovering inverse speeds and the sharp reverse constant}\label{sec:inverse}
Let $F:\Omega\to X$ be as in Theorem~\ref{inverse} (restrict $X$ to the appropriate image domain if necessary) and write $u=F^{-1}$. By the analytic equivalence for metric surfaces \cite[Theorem 6.18]{Nta}, the forward one-sided modulus hypothesis gives a Borel locally $L^2$ weak upper gradient $a$ of $F$ with
\begin{equation}\label{forward}
 F_*(a^2\dd z)\le K m.
\end{equation}
Write $Gm=F_*(a\dd z)$ on the target. This measure is absolutely continuous with respect to $m$: on an $m$-null Borel set \eqref{forward} shows $a=0$ almost everywhere on its preimage. It is locally finite by Cauchy--Schwarz on the preimage of a compact set, which is compact by homeomorphism. In fact for every Borel $A\subset\Omega$,
\begin{equation}\label{Genergy}
 \int_{F(A)}G^2\dd m\le K|A|.
\end{equation}
To prove the inequality first take $A$ contained in a compact region. For nonnegative Borel test functions $f$ supported in $F(A)$,
\[
 \int_{F(A)}fG\dd m=\int_A f(Fz)a(z)\dd z
 \le |A|^{1/2}\left(\int_A f(Fz)^2 a(z)^2\dd z\right)^{1/2}
 \le (K|A|)^{1/2}\|f\|_{L^2(m)}.
\]
Duality (or testing truncated $G$) proves \eqref{Genergy}; exhaustion and monotone convergence extend it to all $A$. In particular $G\in L^2_{\mathrm{loc}}(m)$.

\subsection{An inverse upper gradient from incidence}
Fix a unit vector $e$ in the plane and a relatively compact closed square $S\subset\Omega$ with one pair of sides perpendicular to $e$. For each transverse coordinate $s=z\cdot e$, consider the segment $\ell_s$ in the square lying in this level line, with its Euclidean unit-speed parameter. Along almost every such segment, $F\circ\ell_s$ is absolutely continuous with metric speed at most $a$ evaluated along the segment. To verify this, choose an $L^2$ function having infinite line integrals along the exceptional zero-modulus family for the weak upper gradient $a$: sum admissible densities with summable norms. By Fubini, on almost every parallel segment, both its integral and that of $a$ are finite. Every compact subsegment is therefore nonexceptional, and the upper-gradient endpoint inequality gives absolute continuity and the speed bound. Segment endpoints are included by continuity.

Now form a finite plan of the image segments, parametrizing them by their constant arclength speed on $[0,1]$ and taking $c$ equal to their length. Their lengths are positive since $F$ is injective and the segments are nondegenerate. The plan measure is Lebesgue measure in $s$ on the transverse interval, ignoring the null set of bad segments. Its Borel measurability follows explicitly from the arclength construction: the cumulative length at any time is the supremum of lengths of partitions with rational interior times, hence jointly Borel in segment position and time, and arclength reparameterization uses the generalized inverse of this continuous nondecreasing function. Testing it at rational times and approximating by rational levels gives a Borel reparameterized path into the uniform-path space; because $F$ is injective on each segment $\ell_s$, the cumulative length function $t\mapsto L_s(t)$ is continuous and strictly increasing, so its inverse is uniquely defined and continuous on $[0,L_s(b)]$. By the directional speed bound and Fubini, the averaged length measure of this plan is controlled by the pushforward $F_*(a\mathbf1_S\dd z)$, hence by $Gm$.

The compact set $Y=F(S)$ with its relative metric inherits \eqref{density} and the restricted area. Theorem~\ref{incidence} at $p=2$ therefore applies with $G$ (restricted to $Y$). Any rectifiable curve in $Y$ from $x$ to $y$ has a continuous inverse image joining $u(x)$ and $u(y)$. Its projection to $e$ covers the interval between their projected coordinates by continuity, so it meets the segment $\ell_s$ for every $s$ in that interval. All but a null set of these parameter values belong to the plan; consequently the mean count of intersections with its image paths is at least $|(u(x)-u(y))\cdot e|$. The incidence bound gives
\[
 |(u(x)-u(y))\cdot e|\le\frac\pi2\int_\gamma G\dd s
\]
for modulus almost every rectifiable curve $\gamma$ in $Y$.

Choose a countable dense set of unit vectors $e$; for each such $e$ choose countably many squares oriented as above with compact containment and interiors covering $\Omega$. For each fixed square and direction the exceptional curve family is zero-modulus within $Y$. Choose admissible nonnegative Borel densities $\rho_j$ on $Y$ of $L^2$ norm at most $2^{-j}$. Their sum has finite norm and infinite integral on every exceptional curve; extend the sum by zero outside the closed set $Y$. Any rectifiable target curve having an exceptional subcurve in that $Y$ has infinite integral as well, so its family in $X$ is zero-modulus. Delete the union of these countably many exceptional families. For any remaining rectifiable target curve, fix one of the dense directions and partition its compact parameter interval into subintervals whose images lie in individual $F(S)$: the interiors $F(S^\circ)$ cover its path, so compactness and uniform continuity give such a finite partition. Apply the projection inequality on each subcurve and use the triangle inequality to obtain the same projection bound for the original endpoints. Then take the supremum over the dense directions, which recovers the Euclidean inverse endpoint distance. This proves that
\[
 b_0=(\pi/2)G
\]
is an $L^2_{\mathrm{loc}}$ weak upper gradient of $u$, in particular $u$ is locally Sobolev. Equation \eqref{Genergy} already gives the reverse modulus bound with coefficient $\pi^2K/4$ by the same analytic equivalence. We next improve this bound by replacing the inverse speed estimate with the correct normed differential.

\subsection{Common nondegenerate parameter pieces}
At almost every parameter point $z$, the directional metric derivative of $F$ exists in each direction of a countable dense set, and defines a seminorm $N_z$ with $N_z(v)\le a(z)|v|$. We outline the details together with the simultaneous inverse comparison needed here. Take a countable dense set of points of the metric image, and the real distance coordinates of $F$. The upper-gradient line argument on every selected direction gives absolute continuity of the coordinates along almost every parallel line. On the coordinate axes, integrating by parts along these lines gives weak coordinate gradients in $L^2_{\mathrm{loc}}$ bounded in norm by $\sqrt2a$. Along any fixed other direction their ordinary directional derivatives on lines equal the weak directional derivatives almost everywhere. The supremum of the absolute directional derivatives over the distance coordinates is the metric speed, because endpoint metric distance is the supremum of their absolute differences: integrating their derivatives gives the upper bound on speed and the coordinate difference quotients give the lower bound. Thus the function
$N_z(v)=\sup_i|\nabla f_i(z)\cdot v|$, where $f_i$ are the distance coordinates, is a finite continuous seminorm and satisfies the claimed bound in all directions by dense-direction extension.

The now established upper gradient $b_0$ of $u$ gives actual directional comparison for the composition $u\circ F=\mathrm{id}$. Indeed take an $L^2_{\mathrm{loc}}$ density with infinite integral on each exceptional curve of $u$ on the relevant compact target neighborhoods. Its pullback times $a$ is locally $L^2$ by \eqref{forward}. Along almost every line in each selected direction its integral is finite on compact subsegments, and the actual speed of $F$ on the line is bounded by $a$. Thus these subsegment images are outside the exceptional family for $u$ (constant images give the endpoint inequality directly). With $b_0$ in place of the exceptional density, its product with $a$ also is locally $L^2$ by \eqref{forward} and \eqref{Genergy}. The upper-gradient inequality for $u$ along the image of each such line bounds its inverse speed by $b_0(Fz)$ times the actual metric speed of $F$ there. Differentiating along lines and taking the countable intersection of the full-measure sets gives
\begin{equation}\label{normbound}
 |v|\le b_0(Fz)N_z(v),\qquad N_z(v)\le a(z)|v|
 \quad\text{for all }v
\end{equation}
at almost every parameter point. Here products at $a=0$ are interpreted as zero, since the actual image speed vanishes there, and the product bounds are finite almost everywhere on $a>0$ by the energy pushforward. In particular $a>0$ and $b_0(Fz)<\infty$ at almost every point, and \eqref{normbound} makes $N_z$ a norm, not just a seminorm.

\subsection{Lipschitz pieces and the area formula} On a relatively compact parameter ball, for every distance coordinate the local Poincar\'e estimate gives
\[
 |f_i(z)-f_i(z')|\le C |z-z'|(M_{\rm loc}a(z)+M_{\rm loc}a(z'))
\]
for sufficiently close points, with $M_{\rm loc}$ the centered local Euclidean maximal average on a larger interior ball. This follows by telescoping means on balls of shrinking dyadic radii around $z,z'$ and comparing their largest means on a ball of radius three times the point distance; each step follows from the $L^1$ Poincar\'e inequality and the gradient bound, and continuity gives the limits. On sets where $M_{\rm loc}a$ is bounded, take the supremum over coordinates to obtain Lipschitz pieces. By local integrability the maximal average is finite almost everywhere, so countably many pieces exhaust almost every parameter point after subdividing by sufficiently small parameter regions and finite maximal bounds.

On a piece $P$, almost every $z$ is a line density point of $P$ in each of the selected countable directions, by Fubini. At those points the within-piece first-order expansion
\begin{equation}\label{md}
 d(Fz',Fz)=N_z(z'-z)+o(|z'-z|),\qquad z'\in P,\ z'\to z
\end{equation}
holds. To see this, take a sequence $z_j\in P$ tending to $z$ with unit displacement directions converging to $v$. For a fixed dense direction $e$, the density property supplies points $z+t_je\in P$ with $t_j/|z_j-z|\to1$. The directional metric speed is $N_z(e)$, and the Lipschitz distance comparison between $z_j$ and $z+t_je$ bounds the difference of normalized image distances by $\Lip(F|_P)|v-e|$ in the limit. Let $e\to v$ and use continuity of the seminorm. This proves \eqref{md} for every sequence. Delete the exceptional parameter null sets and refine these pieces using countably many reference norms $N_0$ chosen by uniform sphere approximation to $N_z$. Given $0<\delta<1/2$, subdivide by the radius on which the error of \eqref{md} is bounded by $(\delta/3)\min_{|v|=1}N_0(v)$ times the displacement, and then by diameters smaller than that radius. With the reference approximation within the same error, on a refined piece the distance as well as the norm $N_z$ is within factors $1\pm\delta$ of the reference norm. The error tests are Borel since they can be tested on a countable dense set of the original piece and extended by continuity. Hence refined pieces are bi-Lipschitz; with a fixed choice of $\delta$ and disjointification we obtain countable Borel bi-Lipschitz pieces $A_i$ covering almost every parameter point. One may further select compact subpieces covering almost all of each, to justify all image measurability by compactness and the bi-Lipschitz inverses.

For a norm $N$ on the plane the Hausdorff area is $\Jac(N)$ times Lebesgue area, with $\Jac(N)=\pi/|B_N|$ for its unit ball $B_N$. Indeed a set of $N$-diameter $D$ has Euclidean area at most $(D/2)^2|B_N|$ by applying Brunn--Minkowski to its closure and its negative, since their difference lies in $DB_N$. This gives the lower area factor from Hausdorff covers. Conversely small norm balls cover an open set up to a Euclidean null set by Vitali selection, with normalized cover cost exactly $\Jac(N)$ times their disjoint Euclidean areas. Outer regularity and equivalence of the norm with Euclidean distance give equality for Borel sets. Refine each $A_i$ as in the preceding paragraph for any given $\delta$. On each refined piece the reference norm bounds compare image area to its parameter Lebesgue area times $\Jac(N_0)$ with factors $(1\pm\delta)^2$, and similarly compare $\Jac(N_z)$ to $\Jac(N_0)$ by the relative inclusions of their unit balls. Sum over the image-disjoint refined pieces, valid because $F$ is injective, then let $\delta\downarrow0$. This gives on each $A_i$ the area formula
\begin{equation}\label{area}
 m(F(A))=\int_A J_z\dd z
 \quad (A\subset A_i\text{ Borel}),\qquad J_z=\frac\pi{|B_{N_z}|}.
\end{equation}
Since $\Omega\setminus\bigcup_i A_i$ is Lebesgue null, the pushforward measure $F_*(a\dd z)$ vanishes on $X\setminus\bigcup_i F(A_i)$; in particular, $G=0$ $m$-almost everywhere outside $\bigcup_i F(A_i)$, without requiring Lusin's condition~(N) for $F$.

\subsection{The refined inverse gradient and its bound}
Define $M_z=\max_{|v|=1}N_z(v)$ and $\delta_z=\min_{|v|=1}N_z(v)>0$ on each chosen norm piece. On their image union put $b(Fz)=1/\delta_z$, and put $b=0$ on the complement. We claim $b$ gives a weak upper gradient of $u$. To verify the curve inequality, from the already established gradient $b_0$ remove the zero-modulus family of target curves on which $u$ is not absolutely continuous along compact arclength subarcs with metric speed at most $b_0$; this follows by excluding all curves having a subcurve from its exceptional family or an infinite local integral of its $L^2$ bound. For each remaining arclength curve $\gamma$, at almost every parameter time $t$ in the preimage of one of the sets $F(A_i)$, that time is a density point of the preimage and $u\circ\gamma$ is differentiable as a Euclidean-valued absolutely continuous curve. Approaching by other times in the same set and using \eqref{md} gives
\[
 N_{u(\gamma(t))}((u\circ\gamma)'(t))\le1.
\]
In fact the image distance is bounded by the arclength time difference, and the derivative of $u\circ\gamma$ provides the first-order source displacement; dividing by the time difference and taking the limit proves the inequality. Hence $|(u\circ\gamma)'(t)|\le1/\delta_{u(\gamma(t))}=b(\gamma(t))$ there. Off the pieces the earlier speed bound is zero almost everywhere, since $b_0=(\pi/2)G$ vanishes $m$-almost everywhere there. A fixed $m$-null exceptional set can cause a positive length of visiting times only on a zero-modulus family, by taking a Borel null hull of that set and assigning the density $+\infty$ on the hull and zero elsewhere. The density has zero $L^2$ norm and infinite line integral on each curve spending positive arclength there. Thus after also excluding those curves, the inverse speed is bounded by $b$ almost everywhere outside the pieces as well. Integrating along the curve gives the claimed weak upper-gradient inequality. The finite local $L^2$ norm of $b$ will follow from the exact bound below.

On the parameter pieces use the pushforward bound \eqref{forward}, the area formula \eqref{area}, and $M_z\le a(z)$ to obtain almost everywhere
\[
 k_z:=\frac{M_z^2}{J_z}\le K .
\]
Indeed restricting the pushforward to $F(A)$ for Borel $A$ in the piece yields $\int_A a^2\dd z\le K\int_A J_z\dd z$. Write $R_z=M_z/\delta_z\ge1$. The convex body $M_zB_{N_z}$ contains the Euclidean closed unit disk (since $N_z(v)\le M_z|v|$) and a pair of antipodal points at distance $R_z$ from the origin (use a direction attaining the minimum $\delta_z$). Therefore
\[
 k_z=\frac{|M_zB_{N_z}|}{\pi}\ge H(R_z).
\]
For the area calculation, rotate the antipodal points to $(\pm R,0)$. The tangent from $(R,0)$ to the unit disk has contact abscissa $1/R$ and contact height $\sqrt{1-1/R^2}$. The two tangent segments and the circular arc between contacts enclose, outside the disk, area $\sqrt{R^2-1}-\arccos(1/R)$: the two triangles formed by the origin and the tangent segments have total area $\sqrt{R^2-1}$, and the intervening unit-disk sector has area $\arccos(1/R)$. The opposite endpoint gives the same addition. Thus the hull has total area $\pi+2(\sqrt{R^2-1}-\arccos(1/R))=\pi H(R)$, including $R=1$ by continuity. This proves the body bound.

For $R>1$,
\[
 H'(R)=\frac2\pi\sqrt{1-1/R^2},\qquad
 2H(R)-RH'(R)=\frac2\pi\bigl(\sqrt{R^2-1}+2\arcsin(1/R)\bigr)>0.
\]
Thus $H(1)=1$, $H$ is strictly increasing to infinity, and $R^2/H(R)$ is increasing on $[1,\infty)$. Since $H(R_z)\le k_z\le K$, in particular $K\ge1$, and
\[
 \frac{J_z}{\delta_z^2}=\frac{R_z^2}{k_z}\le\frac{R_z^2}{H(R_z)}
 \le\frac{(H^{-1}(K))^2}{K}.
\]
Integrating using \eqref{area} on the disjoint pieces gives for every Borel $A\subset\Omega$
\[
 \int_{F(A)} b^2\dd m
   = \sum_i\int_{A\cap A_i}\frac{J_z}{\delta_z^2}\dd z
   \le\frac{(H^{-1}(K))^2}{K}|A|.
\]
This proves local square integrability of the weak upper gradient $b$ and the desired pushforward energy bound for the inverse. The analytic equivalence of \cite[Theorem 6.18]{Nta} applied to $u=F^{-1}$ gives the reverse modulus inequality of Theorem~\ref{inverse} for every curve family.

\subsection{Optimality for every prescribed constant}
The following normed plane attains both the forward constant $K$ and the inverse constant $R^2/K$. Fix $R=H^{-1}(K)$ and let the target be the normed plane with unit ball equal to the convex hull of the Euclidean unit disk and the two points $(\pm R,0)$. Consider the identity map $F$ from the Euclidean plane to this normed plane. In the norm $N$ the maximal directional scale on the Euclidean unit circle is one, realized in the vertical direction; its minimum is $1/R$ in the horizontal direction. Indeed the convex hull contains the unit disk, lies in the radius-$R$ disk, and has exact vertical support height one and horizontal radius $R$. Its area is $\pi H(R)=\pi K$ by the calculation above, so the target Jacobian is $J=1/K$. The forward identity has constant upper gradient one and the inverse constant $R$. Their energy inequalities give respectively $K$ and $R^2/K$ as modulus bounds. To see that neither can be improved, take the family of all vertical unit segments in the unit square for the forward comparison. Its Euclidean modulus is one, while its normed-plane modulus is $J/N(e_2)^2=1/K$ by H\"older on each parallel segment and constant optimal density $1/N(e_2)$ on the square. For the horizontal unit segments the corresponding normed modulus is $J/N(e_1)^2=R^2/K$, while the Euclidean modulus is again one. These families give the exact forward and reverse ratios. The target normed plane meets \eqref{density} at every point, since its ball measures are $\Jac(N)|B_N|r^2=\pi r^2$. For $K=1$, $R=1$ and the example is Euclidean. This proves optimality and completes Theorem~\ref{inverse}.

\section*{Declaration of AI assistance}
OpenAI's ChatGPT was used extensively in the mathematical exploration, development of proofs, computational checks, literature review, and preparation of this manuscript. The authors directed the research and selected the results presented in this work. The authors take full responsibility for the mathematical claims and the final manuscript.


\begin{thebibliography}{9}
\bibitem{ADS} L. Ambrosio, S. Di Marino and G. Savar\'e, On the duality between $p$-modulus and probability measures, \emph{J. Eur. Math. Soc.} \textbf{17} (2015), 1817--1853, \url{https://doi.org/10.4171/JEMS/546}.
\bibitem{NR} D. Ntalampekos and M. Romney, Polyhedral approximation and uniformization for non-length surfaces, \emph{J. Eur. Math. Soc.} \textbf{28} (2026), no.~9, 3755--3812, \url{https://doi.org/10.4171/jems/1538}.
\bibitem{Nta} D. Ntalampekos, Uniformization of metric surfaces: a survey, arXiv:2505.02697v1 (2025), \url{https://arxiv.org/abs/2505.02697v1}.
\bibitem{Raj} K. Rajala, \emph{Uniformization of two-dimensional metric surfaces}, arXiv:1412.3348v2 (2016), \url{https://arxiv.org/abs/1412.3348v2}.
\bibitem{Rom} M. Romney, \emph{Quasiconformal parametrization of metric surfaces with small dilatation}, Indiana Univ. Math. J. \textbf{68} (2019), 1003--1011, \url{https://arxiv.org/abs/1703.05891v2}.
\end{thebibliography}
\end{document}